\documentclass[reqno, 11pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,microtype,xcolor,xurl}
\usepackage[margin=1.05in]{geometry}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}

\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{conjecture}{Conjecture}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\R}{\mathbb{R}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\Hs}{\mathcal{H}_s}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\dd}{\mathrm{d}}
\newcommand{\e}{\mathrm{e}}
\newcommand{\reg}{\mathrm{reg}}
\DeclareMathOperator{\ind}{ind}
\DeclareMathOperator{\rad}{rad}
\DeclareMathOperator{\ran}{ran}
\DeclareMathOperator{\Span}{span}
\DeclareMathOperator{\diag}{diag}

\title{A Sharp Dirichlet--Neumann Eigenvalue Comparison on Planar Lipschitz Open Sets}
\date{}

\dedicatory{This manuscript was submitted to arXiv on
December 13, 2026, and is currently on hold.
In the meantime, we are making it available on
Hexagon to facilitate the timely dissemination
of our results.}

\author[Y.~Li]{Yulong Li}
\thanks{Y. Li is partially supported by the National Natural Science Foundation of China (Grant No. 12571064).}
\address{School of Mathematical Sciences, University of Science and Technology of China, Hefei 230026, P.~R.~China}
\email{liyulon@mail.ustc.edu.cn}

\author[Q.~Tang]{Quanyu Tang}
\thanks{Q. Tang is partially supported by the National Key Research and Development Program of China (Grant No. 2023YFA1010201).}
\address{School of Mathematical Sciences, University of Science and Technology of China, Hefei 230026, P.~R.~China}
\email{tangquanyu@mail.ustc.edu.cn}

\author[Z.~Wang]{Zuoqin Wang}
\thanks{Z. Wang is partially supported by the National Natural Science Foundation of China (Grant No. 12571064).}
\address{School of Mathematical Sciences, University of Science and Technology of China, Hefei 230026, P.~R.~China}
\email{wangzuoq@ustc.edu.cn}

\author[H.~Zhang]{Haiqi Zhang}
\address{School of Mathematics, Shandong University, Jinan 250100, P.~R.~China}
\email{ZHQAQ2024@outlook.com}

\begin{document}

\begin{abstract}
We prove that on every bounded planar Lipschitz open set, the $(j+2)$-nd Neumann eigenvalue of the Laplacian is strictly smaller than the $j$-th Dirichlet eigenvalue for every $j\geq1$. The index shift of two is optimal. This answers a question of Levine and Weinberger in dimension two. Our proof builds on Safarov's index formula and relies on two key ingredients: an analytic construction of solutions with plane-wave boundary values that overcomes the topological obstruction on multiply connected domains, and an index comparison on a larger domain.
\end{abstract}

\maketitle

\section{Introduction}

Let $\Omega\subset\R^d$, $d\geq2$, be a bounded Lipschitz open set. We use the positive Laplacian
\[
\Delta=-\sum_{k=1}^d\partial_{x_k}^2
\]
and denote its Dirichlet and Neumann eigenvalues by
\[
0<\lambda_1^D(\Omega)\leq\lambda_2^D(\Omega)\leq\cdots,\qquad 0=\lambda_1^N(\Omega)\leq\lambda_2^N(\Omega)\leq\cdots,
\]
where eigenvalues are counted with multiplicities. The variational principle immediately gives $\lambda_j^N\leq\lambda_j^D$ for every $j\geq1$. A natural question is whether the index of the Neumann eigenvalue can be increased in this comparison. In 1952, P\'olya~\cite{Pol52} proved that $\lambda_2^N<\lambda_1^D$ for bounded domains. Nearly four decades later, Friedlander~\cite{Fri91} established the inequality $\lambda_{j+1}^N\leq\lambda_j^D$ for bounded domains with $C^1$ boundary by relating the difference between the Dirichlet and Neumann counting functions to the negative spectrum of the Dirichlet-to-Neumann operator. Filonov~\cite{Fil05} subsequently obtained the strict inequality $\lambda_{j+1}^N<\lambda_j^D$ for bounded open sets with compact embedding $H^1(\Omega)\hookrightarrow L^2(\Omega)$ by a variational argument using plane waves.

Under convexity assumptions, a larger index shift can be achieved. Payne~\cite{Pay55} proved that $\lambda_{j+2}^N<\lambda_j^D$ for bounded convex planar domains with $C^2$ boundary. Levine and Weinberger~\cite{LW86} established the higher-dimensional inequality $\lambda_{j+d}^N<\lambda_j^D$ for bounded convex domains with $C^{2,\alpha}$ boundary for some $\alpha\in(0,1)$. By approximation, they also obtained $\lambda_{j+d}^N\leq\lambda_j^D$ for arbitrary bounded convex domains. They further raised the question of whether the strict inequality holds without the convexity assumption~\cite[p.~207]{LW86}; see also~\cite[Remark~3.9]{BLP09}.

\begin{conjecture}
    \label{conj:comparison}
    Let $d\geq2$. Every bounded Lipschitz open set $\Omega\subset\R^d$ satisfies
    \[
        \lambda_{j+d}^N(\Omega)<\lambda_j^D(\Omega),\qquad j\geq1.
    \]
\end{conjecture}

Several approaches to improving the index shift on general open sets have been considered. Benguria, Levitin and Parnovski~\cite[Remark~3.9]{BLP09} proposed extending Filonov's argument by using additional plane waves. Safarov~\cite{Saf08} developed Friedlander's counting formula in a general framework of quadratic forms, including the case where the spectral parameter is an eigenvalue; see also~\cite{AM12} for further developments of the Dirichlet-to-Neumann approach. Safarov and Filonov~\cite{SF10} obtained asymptotic estimates for the difference between the Dirichlet and Neumann counting functions. Safarov~\cite[Section~2.3]{Saf13} also obtained a lower bound for this difference in terms of the number of negative eigenvalues of an integral operator associated with plane waves.

For the first Dirichlet eigenvalue, Tang and Zhang~\cite{TZ26}
recently established the strict inequality
$\lambda_3^N<\lambda_1^D$ for bounded planar
Lipschitz domains, and Filonov~\cite{Fil26} proved the
corresponding inequality in dimensions $d\geq3$.

In dimension two, Rohleder~\cite{Roh25} proved the non-strict version of Conjecture~\ref{conj:comparison} for simply connected Lipschitz domains and subsequently established the strict inequality on such domains~\cite{Roh26}. Rohleder's approach uses a joint variational principle for the Dirichlet and Neumann eigenvalues. This principle is based on the fact that the positive spectrum of the Hodge Laplacian on $1$-forms with absolute boundary conditions is the union of the positive Dirichlet and Neumann spectra, counted with multiplicities. Related approaches using the de Rham complex appear in~\cite{FGM25,FGM26,Mur26}; see also~\cite{HMZ26} for eigenvalue comparisons on surfaces. However, the dimension of the kernel of the Hodge Laplacian equals the first Betti number of $\Omega$~\cite[Remark~3.7]{Roh25}. The presence of these zero eigenvalues on multiply connected domains prevents Rohleder's argument from directly yielding the desired index shift.

\medskip
In this paper we prove Conjecture~\ref{conj:comparison} in dimension two.

\begin{theorem}
    \label{thm:main}
    Let $\Omega\subset\R^2$ be a bounded Lipschitz open set. Then
    \begin{equation}
    \label{eq:main}
    \lambda_{j+2}^N(\Omega)<\lambda_j^D(\Omega),\qquad j\geq1.
    \end{equation}
\end{theorem}

The index shift is optimal, since for a disk one has $\lambda_4^N>\lambda_1^D$; see~\cite[Example~4.6]{Roh25}.

We first prove the theorem when $\Omega$ is connected.
If $\Omega$ has $r$ connected components, the argument
also yields the stronger index shift $r+1$ by additivity
of the counting functions; see Remark~\ref{rem:rcompineq}.

Our starting point is Safarov's formula~\cite{Saf08}, asserting that the difference between the number of Neumann eigenvalues below $\lambda$ and the number of Dirichlet eigenvalues at most $\lambda$ is equal to the negative index of $\mathfrak{a}_\lambda$ on $\mathcal{H}_\lambda$, where $\mathcal{H}_s$ is the space of $H^1(\Omega)$ solutions of $(\Delta-s)u=0$ and
\[
\mathfrak{a}_s(u,v)=\int_\Omega\bigl(\nabla u\cdot\nabla\overline v-su\overline v\bigr)~\dd x.
\]
It therefore suffices to prove that
\[
\ind(\mathfrak{a}_\lambda|_{\mathcal{H}_\lambda})\geq2
\]
at every Dirichlet eigenvalue $\lambda$.

Suppose for a contradiction that this index is at most one.
We can then choose a plane wave $e\in\mathcal{H}_\lambda$
such that $\mathfrak{a}_\lambda$ is nonnegative on the
$\mathfrak{a}_\lambda$-orthogonal complement of $e$ in
$\mathcal{H}_\lambda$. After a rotation of coordinates,
we may assume that
$e(x)=\e^{i\sqrt{\lambda}x_1}$.
 
Starting from this choice of $e$, the proof has three main stages. We first construct suitable linear combinations orthogonal to $e$ and derive the associated energy identities. We then establish an index comparison on a larger domain. Finally, we construct the required solution families real-analytically across the Dirichlet eigenvalue and remove their possible singularities, thereby completing the contradiction. The key new ingredients are an analytic construction of boundary coefficients that overcomes the topological obstruction to exactness on multiply connected domains, and an index comparison on a larger domain.
 
We first illustrate the underlying construction in the simply connected case, where the topological obstruction is
absent and the argument can be completed directly. For $s$ near but different from $\lambda$, we prescribe the plane waves $e_\xi(x)=\e^{i\xi\cdot x}$, $\xi\in\R^2$, as boundary values of solutions $h_s(\xi)$ of $(\Delta-s)u=0$. Since $h_s(\xi)$ and $e_s(x)=\e^{i\sqrt{s}x_1}$ satisfy the same equation, the $1$-form
\[
-i*\bigl(\overline{e_s}~dh_s(\xi)-h_s(\xi)~d\overline{e_s}\bigr)
\]
is closed and hence exact. A primitive of this form yields a second solution $g_s(\xi)$ of $(\Delta-s)g_s(\xi)=0$.  We then form linear
combinations $\Phi_s(\xi)$ of $h_s(\xi)$ and $g_s(\xi)$
such that
$\mathfrak{a}_s(\Phi_s(\xi),e_s)=0$.  
A key feature of this construction is the energy identity
\[
\mathfrak{a}_s(\Phi_s(\xi),\Phi_s(\xi))=(|\xi|^2-s)\mathfrak{a}_s(h_s(\xi),h_s(\xi)).
\] 
Although these solution families may have poles at
$s=\lambda$, comparison of the residues in this identity,
together with the index assumption and real analyticity
in $\xi$, allows us to remove the poles. In the simply
connected case, the resulting vanishing of the residues
contradicts the completeness of plane waves in
$L^2(\Omega)$. This gives an alternative proof of Rohleder's strict inequality~\cite{Roh26}, as explained in Remark~\ref{rem:simply-connected}.

On a multiply connected domain, two additional
difficulties arise. First, the closed $1$-form associated with $h_s(\xi)$ need not be exact. We overcome this topological obstruction
by prescribing boundary values
\[
h_s(\xi)|_{\Gamma_j}=c_j(s,\xi)e_\xi
\]
on each boundary component $\Gamma_j$, where $\Gamma_0$
is the outer boundary. Exactness is equivalent to
$b_1(\Omega)$ homogeneous linear conditions on the
$b_1(\Omega)+1$ coefficients. The crucial point is to
choose these coefficients real-analytically in $(s,\xi)$
across $\lambda$, while ensuring that
$c_0(\lambda,\cdot)$ is not identically zero. 
We achieve this by a suitable regularization of the
coefficient matrix, whose nondegeneracy at $s=\lambda$
is established using the index assumption.

Second, the vanishing of the residues no longer directly
implies the desired contradiction. Instead, we use the
nonnegativity of $\mathfrak{a}_\lambda$ on the orthogonal
complement of $e$ and compare indices on a larger open
set $G$ whose Dirichlet spectrum does not contain
$\lambda$. Extending the constructed solutions to $G$,
we obtain an upper bound for the negative index of their
span in terms of
\[
\mathcal{N}_G^D(\lambda)
-\overline{\mathcal{N}}^D(\lambda),
\]
where $\mathcal{N}_G^D(\lambda)$ counts the Dirichlet eigenvalues of $G$ below $\lambda$, while $\overline{\mathcal{N}}^D(\lambda)$ counts those of $\Omega$ at most $\lambda$. 
On the other hand, the polarized energy identity and
Fourier analysis show that this index must be at least
$\mathcal{N}_G^D(\lambda)$, a contradiction.

\medskip 

The paper is organized as follows. In
Section~\ref{sec:preliminaries}, we establish the
spectral reduction and an exactness criterion for the
associated closed $1$-forms. In
Section~\ref{sec:comparison}, we derive the energy
identities and prove the larger-domain index comparison,
assuming the existence of a suitable family of solutions.
Finally, in Section~\ref{sec:proof}, we construct such
a family near each Dirichlet eigenvalue and remove its
possible singularities, completing the proof of  Theorem~\ref{thm:main}.

\subsection*{Lean formalization}

Theorem~\ref{thm:main} has been fully formalized in
Lean~4 using Mathlib, with no axioms beyond the
standard axioms of Lean.
The source code is available on
\href{https://github.com/QuanyuTang/planar-neumann-dirichlet-comparison-palomar}{GitHub}.

\subsection*{Statement on AI usage}

The authors acknowledge the use of AI tools for
exploratory discussions and language refinement
during the preparation of this work. ChatGPT assisted
in developing certain technical arguments in the
proof of the main theorem. OpenAI's Codex assisted with the Lean~4
formalization of the main theorem of this paper.
The authors have reviewed and revised all
AI-assisted material and take full responsibility
for all mathematical statements, proofs, and
conclusions in this paper.

\section{Reduction and properties of the solution space}
\label{sec:preliminaries}

\subsection{Reduction to a lower bound on the index}

From this point until the proof of Theorem~\ref{thm:main}, we assume throughout that $\Omega\subset\R^2$ is a bounded connected Lipschitz open set. All function spaces are taken over $\C$. For differential forms on a bounded Lipschitz open set $G\subset\R^2$, we write
\[
\ip{\alpha}{\beta}_G=\int_G\alpha\wedge *\overline\beta,
\]
where $*$ is the Hodge star for the standard orientation. For $\#\in\{D,N\}$, let $\Delta_G^\#$ denote the Dirichlet or Neumann Laplacian on $G$, respectively. Set
\[
\mathcal{N}_G^\#(s)=\#\{j:\lambda_j^\#(G)<s\},\qquad \overline{\mathcal{N}}_G^\#(s)=\#\{j:\lambda_j^\#(G)\leq s\}.
\]
When $G=\Omega$, we omit $G$ from the notation for operators, forms, counting functions and inner products. We write $E^\#(s)=\ker(\Delta^\#-s)$.

For $s>0$, define
\[
\mathfrak{a}_s^G(u,v)=\ip{du}{dv}_G-s\ip{u}{v}_G,\qquad u,v\in H^1(G),
\]
and
\[
\Hs=\{u\in H^1(\Omega):\mathfrak{a}_s(u,v)=0,~\forall v\in H^1_0(\Omega)\}.
\]
Thus $\Hs$ consists of the weak solutions of $(\Delta-s)u=0$, and $H^1_0(\Omega)\cap\Hs=E^D(s)$. If $s\notin\sigma(\Delta^D)$, the Dirichlet problem gives the $\mathfrak{a}_s$-orthogonal decomposition
\[
H^1(\Omega)=H^1_0(\Omega)\oplus\Hs.
\]

We recall that the index $\ind(\mathfrak{b})$ of a Hermitian form $\mathfrak{b}$ is the supremum of the dimensions of subspaces on which it is negative definite, while its radical $\rad(\mathfrak{b})$ is the set of vectors orthogonal to the whole space with respect to $\mathfrak{b}$. 
The following identities are due to Safarov.  

\begin{lemma}[\cite{Saf08}, Lemma~1.2 and Theorem~1.7]
    \label{lem:forms}
    For every $s>0$,
    \begin{align}
    \label{eq:resonant-index}
    \ind(\mathfrak{a}_s|_{\Hs})&=\mathcal{N}^N(s)-\overline{\mathcal{N}}^D(s),\\
    \label{eq:radical}
    \rad(\mathfrak{a}_s|_{\Hs})&=E^D(s)\oplus E^N(s).
    \end{align}
\end{lemma}

When $s\notin\sigma(\Delta^D)$, both identities follow from the orthogonal decomposition above and the variational principle.

By~\eqref{eq:resonant-index}, the desired eigenvalue
inequality~\eqref{eq:main}  is equivalent to
\[
\mathcal{N}^N(\lambda)\geq\overline{\mathcal{N}}^D(\lambda)+2
\]
at every Dirichlet eigenvalue $\lambda$. Indeed, if~\eqref{eq:main} holds, then taking $j=\overline{\mathcal{N}}^D(\lambda)$ gives $\mathcal{N}^N(\lambda)\geq j+2$. Conversely, taking $\lambda=\lambda_j^D$ we obtain $\lambda_{j+2}^N(\Omega)<\lambda_j^D(\Omega)$. By~\eqref{eq:resonant-index}, it therefore suffices to prove
\begin{equation}
\label{eq:target}
\ind(\mathfrak{a}_\lambda|_{\mathcal{H}_\lambda})\geq2,\qquad \lambda\in\sigma(\Delta^D).
\end{equation}

To prove~\eqref{eq:target}, we will assume for a contradiction that the index is at most one. The following elementary fact plays a key role in our proof. For a Hermitian form $\mathfrak{b}$, we denote by $W^{\perp_{\mathfrak{b}}}$ the orthogonal complement of a subspace $W$ with respect to $\mathfrak{b}$, and write $e^{\perp_{\mathfrak{b}}}$ for $(\C e)^{\perp_{\mathfrak{b}}}$.

\begin{lemma}
    \label{lem:cone}
    Let $\mathfrak{b}$ be a Hermitian form on a complex vector space $V$ with $\ind\mathfrak{b}\leq1$. If $\mathfrak{b}(e,e)=0$ and $e\notin\rad\mathfrak{b}$, then
    \[
        \mathfrak{b}|_{e^{\perp_{\mathfrak{b}}}}\geq0,\qquad \{h\in e^{\perp_{\mathfrak{b}}}:\mathfrak{b}(h,h)=0\}=\C e\oplus\rad\mathfrak{b}.
    \]
\end{lemma}

\begin{proof}
    Choose $v$ with $\mathfrak{b}(e,v)\ne0$ and set $W=\Span\{e,v\}$. The restriction of $\mathfrak{b}$ to $W$ is nondegenerate and has one positive and one negative eigenvalue. Hence we have the $\mathfrak{b}$-orthogonal decomposition
    \[
        V=W\oplus W^{\perp_{\mathfrak{b}}}.
    \]
    By the index assumption, $\mathfrak{b}$ is nonnegative on $W^{\perp_{\mathfrak{b}}}$. Moreover, the above decomposition gives
    \[
        \rad(\mathfrak{b}|_{W^{\perp_{\mathfrak{b}}}})=\rad\mathfrak{b}.
    \]
    Since $\mathfrak{b}(e,e)=0$ and $\mathfrak{b}(e,v)\ne0$, we have $W\cap e^{\perp_{\mathfrak{b}}}=\C e$, and hence
    \[
        e^{\perp_{\mathfrak{b}}}=\C e\oplus W^{\perp_{\mathfrak{b}}}.
    \]
    Thus, for any $h=ce+w\in e^{\perp_{\mathfrak{b}}}$ with $w\in W^{\perp_{\mathfrak{b}}}$, we have
    \[
        \mathfrak{b}(h,h)=\mathfrak{b}(w,w)\geq0.
    \]
    Since the zero set of a nonnegative Hermitian form coincides with its radical, equality holds if and only if $w\in\rad\mathfrak{b}$. This completes the proof.
\end{proof}

\subsection{A closed \texorpdfstring{$1$}{1}-form and its exactness}

Let $b=b_1(\Omega)$ be the first Betti number. Denote the boundary components by $\Gamma_0,\ldots,\Gamma_b$, with $\Gamma_0$ the outer component. Let $O$ and $H_j$ be the bounded domains enclosed by $\Gamma_0$ and $\Gamma_j$, respectively, so that
\[
\Omega=O\setminus\bigcup_{j=1}^b\overline{H_j}.
\]
Write $e_\xi(x)=\e^{i\xi\cdot x}$. For a fixed $s>0$, put $e=e_{(\sqrt{s},0)}$ and $D_{\sqrt{s}}=\{\xi\in\R^2:|\xi|<\sqrt{s}\}$.

For $u\in H^1(\Omega)$, set
\[
\alpha_{u,s}=\overline{e}du-u~d\overline{e},\qquad \beta_{u,s}=-i*\alpha_{u,s}.
\]
When $u\in\Hs$, a direct calculation gives
\[
d\beta_{u,s}=i\overline{e}(\Delta u-su)~dx_1\wedge dx_2=0.
\]
Given $h\in\Hs$, we consider the equation
\begin{equation}
\label{eq:transform}
d(\overline{e}g)=\beta_{h,s}
\end{equation}
in $H^1(\Omega)$. In coordinates, this equation reads
\[
g_{x_1}=i\sqrt{s}g+ih_{x_2},\qquad g_{x_2}=-ih_{x_1}+\sqrt{s}h.
\]
Any such $g$ belongs to $\Hs$, since differentiation in the sense of distributions gives
\[
\Delta g=-i\sqrt{s}g_{x_1}-\sqrt{s}h_{x_2}=sg.
\]

Choose real-valued smooth functions $\chi_j$, $0\leq j\leq b$, equal to one near $\Gamma_j$ and zero near the other boundary components. Define
\[
\ell_{j,s}(u)=\ip{\alpha_{u,s}}{d\chi_j}=i\int_\Omega d\chi_j\wedge\beta_{u,s},\qquad 1\leq j\leq b,
\]
and write $\ell_s(u)=(\ell_{1,s}(u),\ldots,\ell_{b,s}(u))^T$. For $u\in\Hs$, $\alpha_{u,s}$ is coclosed since $\beta_{u,s}=-i*\alpha_{u,s}$ is closed. Green's formula gives
\begin{equation}
\label{eq:flux}
\ell_{j,s}(u)=\int_{\Gamma_j}\overline{e}(\partial_\nu u+i\sqrt{s}\nu_1u)~\dd\sigma.
\end{equation}
Here we used $\partial_\nu\overline{e}=-i\sqrt{s}\nu_1\overline{e}$. The boundary integral is understood as a trace duality. In particular, its value is independent of the choice of $\chi_j$.

Let
\[
Z=\{\beta\in L^2(\Lambda^1T^*\Omega):d\beta=0\}.
\]
By~\cite[Theorem~4.9(b) and Remark~4.10]{CM10}, we have
\[
\dim(Z/dH^1(\Omega))=b.
\]
Since each $d\chi_j$ is compactly supported in $\Omega$, integration by parts shows that
\[
\int_\Omega d\chi_j\wedge df=0,\qquad f\in H^1(\Omega).
\]
Thus the integrals define a linear map
\[
\mathcal{L}:Z/dH^1(\Omega)\longrightarrow\C^b,\qquad [\beta]\longmapsto\left(\int_\Omega d\chi_j\wedge\beta\right)_{j=1}^b.
\]
We claim that $\mathcal{L}$ is surjective. Let $w_j\in H^1(\Omega)$ be the real-valued harmonic function with the same trace as $\chi_j$. Then $*dw_j\in Z$, and since $\chi_i-w_i\in H^1_0(\Omega)$, we have
\[
    \int_\Omega d\chi_i\wedge *dw_j=\ip{dw_j}{d\chi_i}=\ip{dw_j}{dw_i}.
\]
The vectors $\mathcal{L}([*dw_j])$, $1\leq j\leq b$, are linearly independent. Indeed, if $\sum_{j=1}^bt_j\mathcal{L}([*dw_j])=0$, then
\[
    \sum_{j=1}^bt_j\ip{dw_j}{dw_i}=0,\qquad 1\leq i\leq b.
\]
Multiplying by $\overline{t_i}$ and summing over $i$, we obtain
\[
    \left\|\sum_{j=1}^bt_jdw_j\right\|_{L^2(\Lambda^1T^*\Omega)}^2=0.
\]
Thus $\sum_{j=1}^bt_jw_j$ is constant. Its zero trace on $\Gamma_0$ implies that this constant is zero, and its traces on $\Gamma_j$, $1\leq j\leq b$, give $t_j=0$. Hence $\mathcal{L}$ is surjective and, by the dimension equality, is an isomorphism. 
Consequently, we obtain the following criterion.
\begin{lemma}\label{lem:exactness}
	 A closed $L^2$ $1$-form $\beta$ admits an $H^1$ primitive if and only if
	 \[
	 \int_\Omega d\chi_j\wedge\beta=0,\qquad 1\leq j\leq b.
	 \]
\end{lemma}
We next fix a bounded linear choice of primitive on
$dH^1(\Omega)$. 
For each $\beta\in dH^1(\Omega)$, there exists a unique primitive $\mathcal{S}\beta\in H^1(\Omega)$ satisfying
\[
d\mathcal{S}\beta=\beta,\qquad \int_\Omega\mathcal{S}\beta~\dd x=0.
\]
By the Poincar\'e inequality,
\[
\|\mathcal{S}\beta\|_{H^1(\Omega)}\lesssim\|\beta\|_{L^2(\Lambda^1T^*\Omega)}.
\]
It follows that $dH^1(\Omega)$ is closed in $L^2(\Lambda^1T^*\Omega)$ and that
\[
\mathcal{S}:dH^1(\Omega)\longrightarrow H^1(\Omega)
\]
is a bounded linear operator.
By Lemma~\ref{lem:exactness},~\eqref{eq:transform} admits a solution if and only if $\ell_s(h)=0$. In this case, we may take
\begin{equation}
\label{eq:primitive}
g=e\mathcal{S}\beta_{h,s}.
\end{equation}
All other solutions differ by a multiple of $e$.

\section{An index comparison}
\label{sec:comparison}

\subsection{Orthogonality and energy identities}
\label{subsec:orthogonal-combination}
Fix a Dirichlet eigenvalue $s=\lambda$ and assume that
$\ind(\mathfrak{a}_\lambda|_{\mathcal H_\lambda})\leq1$.
Choose the plane wave $e$ outside the radical. 
Since $\mathfrak{a}_\lambda(e,e)=0$, Lemma~\ref{lem:cone} then implies that $\mathfrak{a}_\lambda$ is nonnegative on the orthogonal complement of $e$ in $\mathcal{H}_\lambda$. This motivates the construction below: from a pair of solutions related by~\eqref{eq:transform}, we seek a linear combination orthogonal to $e$. The computation is valid for every $s>0$.

Let $h_\xi\in\Hs$, $\xi\in\R^2$, have boundary values
\begin{equation}
\label{eq:family}
h_\xi|_{\Gamma_j}=c_j(\xi)e_\xi,\qquad 0\leq j\leq b,
\end{equation}
where $c_j(\xi)\in\C$. If~\eqref{eq:transform} admits a solution for $h=h_\xi$, denote such a solution by $g_\xi\in\Hs$. To determine the coefficients of the desired combination, we first compute the pairings of $h_\xi$ and $g_\xi$ with $e$.

Let $\nu=(\nu_1,\nu_2)$ be the outward unit normal and $\tau=(-\nu_2,\nu_1)$ the induced tangent. On $\Gamma_j$, $j\geq1$, the normal is the negative of the outward normal of $H_j$. Taking normal components in~\eqref{eq:transform} and its inverse gives
\begin{equation}
\label{eq:traces}
\begin{split}
\partial_\nu g&=i\sqrt{s}\nu_1g+i\partial_\tau h+\sqrt{s}\nu_2h,\\
\partial_\nu h&=i\partial_\tau g-\sqrt{s}\nu_2g-i\sqrt{s}\nu_1h.
\end{split}
\end{equation}
These are identities in $H^{-\frac{1}{2}}(\partial\Omega)$. Since the trace of $h_\xi$ has bounded tangential derivative on each component, the first identity also gives $\partial_\nu g_\xi\in L^2(\partial\Omega)$.

Put
\[
L_\xi=\ip{c_0(\xi)e_\xi}{e}_O-\sum_{j=1}^b\ip{c_j(\xi)e_\xi}{e}_{H_j}.
\]
Green's formula and the divergence theorem on $O$ and the $H_j$ give
\begin{align*}
\mathfrak{a}_s(h_\xi,e)
&=-i\sqrt{s}\int_{\partial\Omega}\nu_1h_\xi\overline{e}~\dd\sigma\\
&=-i\sqrt{s}\left(c_0(\xi)\int_O\partial_{x_1}(e_\xi\overline{e})~\dd x-\sum_{j=1}^bc_j(\xi)\int_{H_j}\partial_{x_1}(e_\xi\overline{e})~\dd x\right)\\
&=\sqrt{s}(\xi_1-\sqrt{s})L_\xi.
\end{align*}
Applying Green's formula to $\mathfrak{a}_s(g_\xi,e)$ and $\mathfrak{a}_s(e,g_\xi)$, and using~\eqref{eq:traces}, we obtain
\begin{align*}
2\mathfrak{a}_s(g_\xi,e)=\int_{\partial\Omega}(i\partial_\tau h_\xi+\sqrt{s}\nu_2h_\xi)\overline e~\dd\sigma=2\sqrt{s}\int_{\partial\Omega}\nu_2h_\xi\overline e~\dd\sigma=2i\sqrt{s}\xi_2L_\xi.
\end{align*}
Here $\partial_\tau\overline e=i\sqrt{s}\nu_2\overline e$.

These two pairings cancel in the combination
\begin{equation}
\label{eq:Phi}
\Phi_\xi=(\sqrt{s}-\xi_1)g_\xi+i\xi_2h_\xi.
\end{equation}
Thus this combination satisfies the required orthogonality condition
\begin{equation}
\label{eq:orthogonality}
\mathfrak{a}_s(\Phi_\xi,e)=0.
\end{equation}
The two coefficients in~\eqref{eq:Phi} are real analytic in $(s,\xi)$ for $s>0$, as needed for the families constructed in Section~\ref{sec:proof}.

We now compute the energy of these combinations. The polarized identity below will be used to compare $\Omega$ with a larger open set, while its diagonal case will be used to remove poles in Section~\ref{sec:proof}.

\begin{lemma}
    \label{lem:boundary}
    For any two members of the family above,
    \begin{equation}
    \label{eq:polar}
    \mathfrak{a}_s(\Phi_\xi,\Phi_\eta)=(\xi\cdot\eta-s)\mathfrak{a}_s(h_\xi,h_\eta)+[q_\xi q_\eta-(\xi\cdot\eta-s)^2]W(\xi,\eta),
    \end{equation}
    where $q_\xi=|\xi|^2-s$ and
    \[
    W(\xi,\eta)=\ip{c_0(\xi)e_\xi}{c_0(\eta)e_\eta}_O-\sum_{j=1}^b\ip{c_j(\xi)e_\xi}{c_j(\eta)e_\eta}_{H_j}.
    \]
    In particular,
    \begin{equation}
    \label{eq:diagonal}
    \mathfrak{a}_s(\Phi_\xi,\Phi_\xi)=(|\xi|^2-s)\mathfrak{a}_s(h_\xi,h_\xi).
    \end{equation}
\end{lemma}

\begin{proof}
    Expanding~\eqref{eq:Phi}, we obtain
    \begin{align*}
    &\mathfrak{a}_s(\Phi_\xi,\Phi_\eta)-(\xi\cdot\eta-s)\mathfrak{a}_s(h_\xi,h_\eta)\\
    =&(\sqrt{s}-\xi_1)(\sqrt{s}-\eta_1)\bigl(\mathfrak{a}_s(g_\xi,g_\eta)-\mathfrak{a}_s(h_\xi,h_\eta)\bigr)+(\sqrt{s}-\eta_1)\bigl(\sqrt{s}\mathfrak{a}_s(h_\xi,h_\eta)+i\xi_2\mathfrak{a}_s(h_\xi,g_\eta)\bigr)\\
    &+(\sqrt{s}-\xi_1)\bigl(\sqrt{s}\mathfrak{a}_s(h_\xi,h_\eta)-i\eta_2\mathfrak{a}_s(g_\xi,h_\eta)\bigr).
    \end{align*}
    By Green's formula,~\eqref{eq:traces} and tangential integration by parts, we have
    \begin{align*}
    \mathfrak{a}_s(g_\xi,g_\eta)-\mathfrak{a}_s(h_\xi,h_\eta) =\int_{\partial\Omega}\bigl(\partial_\nu g_\xi\overline{g_\eta}-h_\xi\overline{\partial_\nu h_\eta}\bigr)~\dd\sigma=\int_{\partial\Omega}\bigl[i\sqrt{s}\nu_1(g_\xi\overline{g_\eta}-h_\xi\overline{h_\eta})+2\sqrt{s}\nu_2h_\xi\overline{g_\eta}\bigr]~\dd\sigma.
    \end{align*}
    Interchanging $\xi$ and $\eta$, taking the complex conjugate and averaging the two expressions gives
    \[
    \mathfrak{a}_s(g_\xi,g_\eta)-\mathfrak{a}_s(h_\xi,h_\eta)=\sqrt{s}\int_{\partial\Omega}\nu_2(h_\xi\overline{g_\eta}+g_\xi\overline{h_\eta})~\dd\sigma.
    \]
    Using $\partial_\tau h_\xi=i(\xi\cdot\tau)h_\xi$ on $\partial\Omega$, we similarly obtain
    \begin{align*}
    & \sqrt{s}\mathfrak{a}_s(h_\xi,h_\eta)+i\xi_2\mathfrak{a}_s(h_\xi,g_\eta)\\
    =&\int_{\partial\Omega}h_\xi(\sqrt{s}\overline{\partial_\nu h_\eta}+i\xi_2\overline{\partial_\nu g_\eta})~\dd\sigma\\
    =&-\sqrt{s}(\sqrt{s}-\xi_1)\int_{\partial\Omega}\nu_2h_\xi\overline{g_\eta}~\dd\sigma+i\int_{\partial\Omega}\bigl[(s-\xi_2\eta_2)\nu_1+\xi_2(\sqrt{s}+\eta_1)\nu_2\bigr]h_\xi\overline{h_\eta}~\dd\sigma.
    \end{align*}
    We substitute these identities and the conjugate of the last identity, with $\xi$ and $\eta$ interchanged, into the expansion above. All terms involving $g_\xi$ or $g_\eta$ cancel, giving
    \begin{align*}
    &\mathfrak{a}_s(\Phi_\xi,\Phi_\eta)-(\xi\cdot\eta-s)\mathfrak{a}_s(h_\xi,h_\eta)\\
    =&i(\xi_1-\eta_1)(s-\xi_2\eta_2)\int_{\partial\Omega}\nu_1h_\xi\overline{h_\eta}~\dd\sigma+i\bigl((s-\eta_1^2)\xi_2-(s-\xi_1^2)\eta_2\bigr)\int_{\partial\Omega}\nu_2h_\xi\overline{h_\eta}~\dd\sigma.
    \end{align*}
    The boundary values and the divergence theorem give
    \[
    \int_{\partial\Omega}\nu_lh_\xi\overline{h_\eta}~\dd\sigma=i(\xi_l-\eta_l)W(\xi,\eta),\qquad l=1,2.
    \]
    Thus the coefficient of $W(\xi,\eta)$ is
    \[
    (\xi_1\eta_2-\eta_1\xi_2)^2-s|\xi-\eta|^2=q_\xi q_\eta-(\xi\cdot\eta-s)^2.
    \]
    This proves~\eqref{eq:polar}. Taking $\xi=\eta$ gives~\eqref{eq:diagonal}.
\end{proof}

\subsection{Proof of the comparison}

We now formulate the index comparison principle
that will be used in the proof of the main theorem.

\begin{proposition}
    \label{prop:comparison}
    Let $s\geq\lambda_1^D(\Omega)$. Suppose there are functions $c_j:D_{\sqrt{s}}\to\C$, $0\leq j\leq b$, with $c_0$ real analytic and not identically zero, such that for every $\xi\in D_{\sqrt{s}}$ there exists $h_\xi\in\Hs$ satisfying
    \[
    h_\xi|_{\Gamma_j}=c_j(\xi)e_\xi,\qquad 0\leq j\leq b,\qquad \ell_s(h_\xi)=0.
    \]
For each $\xi\in D_{\sqrt{s}}$, let
$g_\xi\in\mathcal H_s$ be a solution of
\eqref{eq:transform} corresponding to $h_\xi$,
which exists by Lemma~\ref{lem:exactness} since
$\ell_s(h_\xi)=0$, and let $\Phi_\xi$ be given by
\eqref{eq:Phi}. Then there exist $m\geq1$ and $\xi_1,\ldots,\xi_m\in D_{\sqrt{s}}$ such that the Hermitian matrix $[\mathfrak{a}_s(\Phi_{\xi_i},\Phi_{\xi_j})]_{i,j=1}^m$ has a negative eigenvalue.
\end{proposition}

Let $c_j,h_\xi,g_\xi$ satisfy the assumptions of Proposition~\ref{prop:comparison}, and let $G$ be a bounded Lipschitz open set containing $\overline O$ with $s\notin\sigma(\Delta_G^D)$. Write $R_G(s)=(\Delta_G^D-s)^{-1}$.

The solution of $(\Delta-s)u=0$ in $G$ with boundary value $e_\xi$ is
\[
u_{G,\xi}=e_\xi-q_\xi R_G(s)e_\xi,
\]
where $q_\xi=|\xi|^2-s$ is as in Lemma~\ref{lem:boundary}. Define the extension
\[
\widetilde{h}_\xi=\begin{cases}
h_\xi&\text{in }\Omega,\\
c_j(\xi)e_\xi&\text{in }H_j,\quad 1\leq j\leq b,\\
c_0(\xi)e_\xi&\text{in }G\setminus\overline O.
\end{cases}
\]
The traces match, so $\widetilde{h}_\xi\in H^1(G)$, and subtracting $c_0(\xi)u_{G,\xi}$ removes its trace on $\partial G$. We divide by $q_\xi$, which is nonzero on $D_{\sqrt{s}}$, to match the factors $q_\xi q_\eta$ in~\eqref{eq:polar}, and set
\[
Z_\xi=\frac{\widetilde{h}_\xi-c_0(\xi)u_{G,\xi}}{q_\xi}\in H^1_0(G).
\]
Both $h_\xi$ and $u_{G,\xi}|_\Omega$ belong to $\Hs$. Hence $Z_\xi|_\Omega\in\Hs$, so every $Z_\xi$ is $\mathfrak{a}_s^G$-orthogonal to the zero extension of every function in $H^1_0(\Omega)$.

Let $X\subset H^1_0(G)$ be the span of the zero extensions of the Dirichlet eigenfunctions of $\Omega$ corresponding to eigenvalues at most $s$. Then
\[
\dim X=\overline{\mathcal{N}}^D(s),\qquad \mathfrak{a}_s^G|_X\leq0.
\]
Let $Y$ be any finite-dimensional subspace of $\Span\{Z_\xi:\xi\in D_{\sqrt{s}}\}$ on which $\mathfrak{a}_s^G$ is negative definite. By the orthogonality above, for $u\in X$ and $v\in Y$,
\[
\mathfrak{a}_s^G(u+v,u+v)=\mathfrak{a}_s^G(u,u)+\mathfrak{a}_s^G(v,v)\leq0,
\]
with strict inequality if $v\ne0$. In particular, $X\cap Y=\{0\}$. Since $s\notin\sigma(\Delta_G^D)$, the variational principle gives
\[
\overline{\mathcal{N}}^D(s)+\dim Y=\dim(X\oplus Y)\leq\mathcal{N}_G^D(s).
\]
Taking the supremum over all such subspaces $Y$, we obtain
\begin{equation}
\label{eq:Z-index}
    \ind\left(\mathfrak{a}_s^G|_{\Span\{Z_\xi:\xi\in D_{\sqrt{s}}\}}\right)\leq\mathcal{N}_G^D(s)-\overline{\mathcal{N}}^D(s).
\end{equation}

We next compute $\mathfrak{a}_s^G(Z_\xi,Z_\eta)$ and relate it to $\mathfrak{a}_s(\Phi_\xi,\Phi_\eta)$. The contribution from the parts added to $\Omega$ is expressed in terms of
\[
J(\xi,\eta)=\ip{c_0(\xi)e_\xi}{c_0(\eta)e_\eta}_{G\setminus\overline O}+\sum_{j=1}^b\ip{c_j(\xi)e_\xi}{c_j(\eta)e_\eta}_{H_j}.
\]
Every matrix $[J(\xi_i,\xi_j)]_{i,j=1}^m$ is a sum of Gram matrices and is therefore positive semidefinite. By the definitions of $\widetilde{h}_\xi$ and $W$, we have
\begin{align*}
\mathfrak{a}_s^G(\widetilde{h}_\xi,\widetilde{h}_\eta)&=\mathfrak{a}_s(h_\xi,h_\eta)+(\xi\cdot\eta-s)J(\xi,\eta),\\
W(\xi,\eta)&=c_0(\xi)\overline{c_0(\eta)}\ip{e_\xi}{e_\eta}_G-J(\xi,\eta).
\end{align*}
Since $u_{G,\xi}$ and $u_{G,\eta}$ are $\mathfrak{a}_s^G$-orthogonal to $H^1_0(G)$,
\begin{align*}
\mathfrak{a}_s^G(u_{G,\xi},u_{G,\eta})&=\mathfrak{a}_s^G(e_\xi,e_\eta)-q_\xi q_\eta\mathfrak{a}_s^G(R_G(s)e_\xi,R_G(s)e_\eta)\\
&=(\xi\cdot\eta-s)\ip{e_\xi}{e_\eta}_G-q_\xi q_\eta\ip{e_\xi}{R_G(s)e_\eta}_G.
\end{align*}
The decomposition $\widetilde{h}_\xi=q_\xi Z_\xi+c_0(\xi)u_{G,\xi}$ is also orthogonal with respect to $\mathfrak{a}_s^G$. Combining the preceding expressions therefore gives
\begin{align*}
q_\xi q_\eta\mathfrak{a}_s^G(Z_\xi,Z_\eta)=\mathfrak{a}_s(h_\xi,h_\eta)-(\xi\cdot\eta-s)W(\xi,\eta)+c_0(\xi)\overline{c_0(\eta)}q_\xi q_\eta\ip{e_\xi}{R_G(s)e_\eta}_G.
\end{align*}
By~\eqref{eq:polar}, the first two terms on the right can be rewritten as
\[
\mathfrak{a}_s(h_\xi,h_\eta)-(\xi\cdot\eta-s)W(\xi,\eta)=\frac{q_\xi q_\eta W(\xi,\eta)-\mathfrak{a}_s(\Phi_\xi,\Phi_\eta)}{s-\xi\cdot\eta}.
\]
Substituting this expression and $W(\xi,\eta)=c_0(\xi)\overline{c_0(\eta)}\ip{e_\xi}{e_\eta}_G-J(\xi,\eta)$ yields the energy identity
\begin{equation}
\label{eq:glue}
    \mathfrak{a}_s^G(Z_\xi,Z_\eta)=c_0(\xi)\overline{c_0(\eta)}P_G(\xi,\eta)-\frac{\mathfrak{a}_s(\Phi_\xi,\Phi_\eta)}{q_\xi q_\eta(s-\xi\cdot\eta)}-\frac{J(\xi,\eta)}{s-\xi\cdot\eta},
\end{equation}
where the terms involving integration over $G$ and the resolvent $R_G(s)$ are collected in
\begin{equation}
\label{eq:kernel}
    P_G(\xi,\eta)=\frac{\ip{e_\xi}{e_\eta}_G}{s-\xi\cdot\eta}+\ip{e_\xi}{R_G(s)e_\eta}_G,\qquad \xi,\eta\in D_{\sqrt{s}}.
\end{equation}
The kernel $P_G$ satisfies $P_G(\xi,\eta)=\overline{P_G(\eta,\xi)}$, so every matrix $[P_G(\xi_i,\xi_j)]_{i,j=1}^m$ is Hermitian. To use~\eqref{eq:glue} to compare negative eigenvalues, we first consider the two terms subtracted on its right-hand side. The geometric series expansion
\begin{equation}
\label{eq:geometric}
    \frac{1}{s-\xi\cdot\eta}=\sum_{n=0}^\infty\frac{(\xi\cdot\eta)^n}{s^{n+1}}
\end{equation}
shows that $[(s-\xi_i\cdot\xi_j)^{-1}]_{i,j=1}^m$ is positive semidefinite: $[\xi_i\cdot\xi_j]_{i,j=1}^m$ is a Gram matrix, and each of its entrywise powers is positive semidefinite by the Schur product theorem. The zeroth power gives the matrix with all entries equal to one. The matrices $[J(\xi_i,\xi_j)]_{i,j=1}^m$ and $[q_{\xi_i}^{-1}q_{\xi_j}^{-1}]_{i,j=1}^m$ are also positive semidefinite. Thus, whenever $[\mathfrak{a}_s(\Phi_{\xi_i},\Phi_{\xi_j})]_{i,j=1}^m$ is positive semidefinite, the two terms subtracted in~\eqref{eq:glue} give positive semidefinite matrices by the Schur product theorem.

By~\eqref{eq:Z-index}, every matrix $[\mathfrak{a}_s^G(Z_{\xi_i},Z_{\xi_j})]_{i,j=1}^m$ has at most $\mathcal{N}_G^D(s)-\overline{\mathcal{N}}^D(s)$ negative eigenvalues. Adding a positive semidefinite matrix cannot increase this number. Therefore, if every matrix associated with $\Phi_\xi$ is positive semidefinite,~\eqref{eq:glue} gives
\begin{equation}
\label{eq:kernel-upper}
    \ind[c_0(\xi_i)\overline{c_0(\xi_j)}P_G(\xi_i,\xi_j)]_{i,j=1}^m\leq\mathcal{N}_G^D(s)-\overline{\mathcal{N}}^D(s)
\end{equation}
for every finite family $\xi_1,\ldots,\xi_m\in D_{\sqrt{s}}$. Here the index of a Hermitian matrix is its number of negative eigenvalues, counting multiplicities.

The remaining ingredient is the exact maximal number of negative eigenvalues of the matrices associated with $P_G$. The following lemma determines this number from~\eqref{eq:kernel}.  

\begin{lemma}
    \label{lem:kernel} 
    Let $G$ be a bounded Lipschitz open set, and let $s>0$ satisfy $s\notin\sigma(\Delta_G^D)$. Then for every finite family $\xi_1,\ldots,\xi_m\in D_{\sqrt{s}}$, the matrix $[P_G(\xi_i,\xi_j)]_{i,j=1}^m$ has at most $\mathcal{N}_G^D(s)$ negative eigenvalues. Moreover, this bound is attained for some finite family. The same holds with $P_G(\xi,\eta)$ replaced by $d(\xi)\overline{d(\eta)}P_G(\xi,\eta)$ whenever $d:D_{\sqrt{s}}\to\C$ is continuous and $\{d\ne0\}$ is dense in $D_{\sqrt{s}}$.
\end{lemma}

\begin{proof}
    For any finite family $\xi_1,\ldots,\xi_m\in D_{\sqrt{s}}$, the matrix with entries $\ip{e_{\xi_i}}{e_{\xi_j}}_G/(s-\xi_i\cdot\xi_j)$ is positive semidefinite by~\eqref{eq:geometric} and the Schur product theorem. Since $R_G(s)$ has exactly $\mathcal{N}_G^D(s)$ negative eigenvalues, the matrix $[\ip{e_{\xi_i}}{R_G(s)e_{\xi_j}}_G]_{i,j=1}^m$ has at most $\mathcal{N}_G^D(s)$ negative eigenvalues by the variational principle. Adding the first positive semidefinite matrix cannot increase this number, which proves the upper bound.

    For the reverse inequality, we use the Fourier transform
    \[
    \mathcal{F}f(\xi)=\widehat{f}(\xi)=\int_{\R^2}\e^{-ix\cdot\xi}f(x)~\dd x.
    \]
    Set $w(\xi)=(s-|\xi|^2)^{1/2}$ on $D_{\sqrt{s}}$ and define the bounded operator
    \[
    T:L^2(D_{\sqrt{s}})\longrightarrow L^2(G),\qquad Ta=\mathcal{F}^{-1}(wa)|_G,
    \]
    where $wa$ is extended by zero. If $\widetilde{u}$ denotes the zero extension of $u$, then
    \[
    T^*u=\frac{1}{(2\pi)^2}w\widehat{\widetilde{u}}|_{D_{\sqrt{s}}}.
    \]
    For $u\in H^1_0(G)$, Plancherel's theorem gives
    \[
    \mathfrak{a}_s^G(u,u)+(2\pi)^2\|T^*u\|_{L^2(D_{\sqrt{s}})}^2=\frac{1}{(2\pi)^2}\int_{|\xi|^2>s}(|\xi|^2-s)|\widehat{\widetilde{u}}(\xi)|^2~\dd\xi.
    \]
    The right-hand side is strictly positive for $u\ne0$, since the Fourier transform of a compactly supported function is analytic. Thus $A=\Delta_G^D-s+(2\pi)^2TT^*$ is strictly positive. It has compact resolvent, so its inverse is bounded and positive.

    Consider the bounded quadratic form
    \[
    \mathfrak{t}(a)=\frac{1}{(2\pi)^2}\|a\|_{L^2(D_{\sqrt{s}})}^2+\ip{Ta}{R_G(s)Ta}_G.
    \]
    Let $u$ be a linear combination of the Dirichlet eigenfunctions of $G$ corresponding to eigenvalues less than $s$, and set $a=(2\pi)^2T^*A^{-1}u$. Since
    \[
    \left(\frac{1}{(2\pi)^2}I+T^*R_G(s)T\right)a=T^*R_G(s)u
    \]
    and $(2\pi)^2TT^*=A-(\Delta_G^D-s)$, we obtain
    \begin{align*}
    \mathfrak{t}(a)=(2\pi)^2\ip{A^{-1}u}{TT^*R_G(s)u}_G
    =\ip{u}{R_G(s)u}_G-\ip{A^{-1}u}{u}_G<0
    \end{align*}
    for $u\ne0$, by the choice of $u$ and the positivity of $A^{-1}$. Thus the map $u\mapsto a$ is injective on the span of these eigenfunctions, and its image is a subspace of dimension $\mathcal{N}_G^D(s)$ on which $\mathfrak{t}$ is negative definite. By approximating a basis of this subspace by functions in $C_c^\infty(D_{\sqrt{s}})$ and using the continuity of $\mathfrak{t}$, we obtain a subspace $E\subset C_c^\infty(D_{\sqrt{s}})$ of the same dimension on which $\mathfrak{t}$ is still negative definite.

    For $a\in E\setminus\{0\}$, by using~\eqref{eq:geometric} and Plancherel's theorem we obtain
    \begin{align*}
    &\frac{1}{(2\pi)^4}\int_{D_{\sqrt{s}}}\int_{D_{\sqrt{s}}}(wa)(\xi)\overline{(wa)(\eta)}P_G(\xi,\eta)~\dd\xi~\dd\eta\\
    =&\ip{Ta}{R_G(s)Ta}_G+\sum_{n=0}^\infty\frac{1}{s^{n+1}}\sum_{l=0}^n\binom{n}{l}\|\partial_{x_1}^l\partial_{x_2}^{n-l}\mathcal{F}^{-1}(wa)\|_{L^2(G)}^2\\
    \leq&\ip{Ta}{R_G(s)Ta}_G+\frac{1}{(2\pi)^2}\int_{D_{\sqrt{s}}}\frac{|(wa)(\xi)|^2}{s-|\xi|^2}~\dd\xi=\mathfrak{t}(a)<0.
    \end{align*}
    Since $E$ is finite dimensional, the negative definiteness of the double integral on $E$ is preserved when we approximate it by Riemann sums over a sufficiently fine uniform grid. In particular, there exist $\xi_1,\ldots,\xi_m\in D_{\sqrt{s}}$ such that
    \[
    \sum_{i,j=1}^m(wa)(\xi_i)\overline{(wa)(\xi_j)}P_G(\xi_i,\xi_j)<0,\qquad a\in E\setminus\{0\}.
    \]
    This implies that the map $a\mapsto((wa)(\xi_i))_{i=1}^m$ is injective on $E$ and that the matrix $[P_G(\xi_i,\xi_j)]_{i,j=1}^m$ has at least $\dim E=\mathcal{N}_G^D(s)$ negative eigenvalues. Combining this with the upper bound proved above, we conclude that this matrix has exactly $\mathcal{N}_G^D(s)$ negative eigenvalues.

    For the second assertion, the continuity of $P_G$ and the density of $\{d\ne0\}$ in $D_{\sqrt{s}}$ imply that restricting the points to $\{d\ne0\}$ does not change the maximal number of negative eigenvalues of the matrices associated with $P_G$. Points at which $d$ vanishes contribute only zero rows and columns to the matrices associated with $d(\xi)\overline{d(\eta)}P_G(\xi,\eta)$. We may therefore restrict to finite families $\xi_1,\ldots,\xi_m$ in $\{d\ne0\}$. Let $D=\diag(d(\xi_1),\ldots,d(\xi_m))$. Then
    \[
    [d(\xi_i)\overline{d(\xi_j)}P_G(\xi_i,\xi_j)]_{i,j=1}^m=D[P_G(\xi_i,\xi_j)]_{i,j=1}^mD^*.
    \]
    Since $D$ is invertible, the two matrices have the same number of negative eigenvalues. Taking the maximum over finite families proves the second assertion.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:comparison}]
    Suppose, for a contradiction, that $[\mathfrak{a}_s(\Phi_{\xi_i},\Phi_{\xi_j})]_{i,j=1}^m$ is positive semidefinite for every finite family $\xi_1,\ldots,\xi_m\in D_{\sqrt{s}}$. Choose a disk $G$ containing $\overline O$ with $s\notin\sigma(\Delta_G^D)$. The construction above applies, and~\eqref{eq:kernel-upper} bounds the number of negative eigenvalues of every matrix associated with $c_0(\xi)\overline{c_0(\eta)}P_G(\xi,\eta)$ by $\mathcal{N}_G^D(s)-\overline{\mathcal{N}}^D(s)$.

    Since $c_0$ is real analytic and not identically zero, its nonzero set is dense in $D_{\sqrt{s}}$. Lemma~\ref{lem:kernel} therefore provides a finite family for which the same matrix has exactly $\mathcal{N}_G^D(s)$ negative eigenvalues. Hence
    \[
    \mathcal{N}_G^D(s)\leq\mathcal{N}_G^D(s)-\overline{\mathcal{N}}^D(s),
    \]
    contradicting $s\geq\lambda_1^D(\Omega)$.
\end{proof}

\section{Proof of the main theorem}
\label{sec:proof}

It remains to construct, at each Dirichlet eigenvalue,
a family satisfying the hypotheses of
Proposition~\ref{prop:comparison}. Under the assumption
that the index is at most one, we first construct
real-analytic boundary coefficients and then show
that the resulting solution family extends regularly
across the eigenvalue. 

\begin{lemma}
    \label{lem:meromorphic-family}
    Let $\lambda\in\sigma(\Delta^D)$, and suppose that
    \begin{equation}
    \label{eq:index-assumption}
    \ind(\mathfrak{a}_\lambda|_{\mathcal{H}_\lambda})\leq1.
    \end{equation}
    Assume that $e=e_{(\sqrt{\lambda},0)}$ satisfies
    \begin{equation}
    \label{eq:seed-choice}
    e|_{\Gamma_0}\notin\{v|_{\Gamma_0}:v\in E^N(\lambda)\}.
    \end{equation}
    Then there exist an open interval $I\subset(0,\infty)$ containing $\lambda$, real analytic functions $c_j:I\times\R^2\to\C$, $0\leq j\leq b$, with $
    c_0\bigl(\lambda,(\sqrt{\lambda},0)\bigr)\ne0$, 
    and a family of solutions $h_s(\xi)\in\Hs$ for $s\in I\setminus\{\lambda\}$ and $\xi\in\R^2$, such that  
    \[
    h_s(\xi)|_{\Gamma_j}=c_j(s,\xi)e_\xi,\qquad 0\leq j\leq b,\qquad \ell_s(h_s(\xi))=0.
    \]
    Moreover, this family has the expansion
    \begin{equation}
    \label{eq:h-residue}
    h_s(\xi)=(s-\lambda)^{-1}a(\xi)+h^{\reg}(s,\xi),
    \end{equation}
    where $a:\R^2\to E^D(\lambda)\cap\ker\ell_\lambda$ and $h^{\reg}:I\times\R^2\to H^1(\Omega)$ are real analytic. When $b=0$, we may take $c_0\equiv1$.
\end{lemma}

\begin{proof}
    By~\eqref{eq:seed-choice} and~\eqref{eq:radical}, $e\notin\rad(\mathfrak{a}_\lambda|_{\mathcal{H}_\lambda})$. Since $\mathfrak{a}_\lambda(e,e)=0$, Lemma~\ref{lem:cone} gives
    \begin{align}
    \label{eq:cone-nonnegative}
    \mathfrak{a}_\lambda|_{e^{\perp_{\mathfrak{a}_\lambda}}\cap\mathcal{H}_\lambda}&\geq0,\\
    \label{eq:cone-zero}
    \{h\in e^{\perp_{\mathfrak{a}_\lambda}}\cap\mathcal{H}_\lambda:\mathfrak{a}_\lambda(h,h)=0\}&=\C e\oplus E^D(\lambda)\oplus E^N(\lambda).
    \end{align}

    Choose an open interval $I\subset(0,\infty)$ about $\lambda$ containing no other Dirichlet eigenvalue. For $s\in I$, put $\varepsilon=s-\lambda$ and $e_s=e_{(\sqrt{s},0)}$. Let $\Pi$ be the $L^2$-orthogonal projection onto $E^D(\lambda)$. For $s\ne\lambda$, the solution with boundary value $e_\xi$ on $\Gamma_j$ and zero on the other components is
    \[
    u_j(s,\xi)=v_j(\xi)-(\Delta^D-s)^{-1}(\Delta-s)v_j(\xi),\qquad v_j(\xi)=\chi_j e_\xi,\quad 0\leq j\leq b.
    \]
    By the spectral decomposition of $\Delta^D$, we have
    \[
    (\Delta^D-s)^{-1}=-\varepsilon^{-1}\Pi+R^{\reg}(s),\qquad R^{\reg}(s)=(I-\Pi)(\Delta^D-s)^{-1}(I-\Pi).
    \]
    As an operator from $L^2(\Omega)$ to $H^1_0(\Omega)$, $R^{\reg}(s)$ extends analytically to $s=\lambda$. It follows that
    \begin{equation}
    \label{eq:uj}
        u_j(s,\xi)=\varepsilon^{-1}\rho_j(\xi)+u_j^{\reg}(s,\xi),\qquad \rho_j(\xi)=\Pi(\Delta-\lambda)v_j(\xi).
    \end{equation}
    Here $u_j^{\reg}$ denotes the regular part and extends to an $H^1(\Omega)$-valued real analytic function on $I\times\R^2$. The residues $\rho_j$ are real analytic on $\R^2$.

    Define the $b\times(b+1)$ matrix and the map $B$ by
    \[
    F_s(\xi)=\bigl[\ell_s(u_0(s,\xi)),\ldots,\ell_s(u_b(s,\xi))\bigr],\qquad B=\ell_\lambda|_{E^D(\lambda)}.
    \]
    Since $s\mapsto\ell_s$ is real analytic and $\ell_\lambda(\rho_j(\xi))=B\rho_j(\xi)$, the matrix
    \[
    F_s(\xi)-\varepsilon^{-1}B\bigl[\rho_0(\xi),\ldots,\rho_b(\xi)\bigr]
    \]
    extends real analytically to $I\times\R^2$. We denote this remainder by $F^{\reg}(s,\xi)$, so that
    \[
    F_s(\xi)=\varepsilon^{-1}B\bigl[\rho_0(\xi),\ldots,\rho_b(\xi)\bigr]+F^{\reg}(s,\xi).
    \]
    Let $P$ be the orthogonal projection of $\C^b$ onto $\ran B$, and put $Q=I-P$. The singular part of $F_s$ has range in $\ran B$. Thus the matrix
    \[
        M_s(\xi)=(\varepsilon P+Q)F_s(\xi)
    \]
    extends analytically to $s=\lambda$, with
    \[
    M_\lambda(\xi)=B\bigl[\rho_0(\xi),\ldots,\rho_b(\xi)\bigr]+QF^{\reg}(\lambda,\xi).
    \]
    Write $M_s^{(j)}$ for the square matrix obtained by deleting column $j$, where the columns are numbered from $0$ to $b$. We use the convention that a $0\times0$ determinant is $1$.

    Set $\xi_*=(\sqrt{\lambda},0)$. We claim that $M_\lambda^{(0)}(\xi_*)$ is invertible. Green's formula and the zero trace of $\phi\in E^D(\lambda)$ give
    \[
    \ip{\phi}{\rho_j(\xi_*)}=\int_{\Gamma_j}\partial_\nu\phi~\overline{e}~\dd\sigma=\ell_{j,\lambda}(\phi),
    \]
    so $[\rho_1(\xi_*),\ldots,\rho_b(\xi_*)]=B^*$. Hence we have
    \[
        M_\lambda^{(0)}(\xi_*)=BB^*+QF^{\reg,(0)}(\lambda,\xi_*).
    \]
    Suppose $M_\lambda^{(0)}(\xi_*)c=0$. Applying $P$ and using $PB=B$ and $PQ=0$, we obtain $BB^*c=0$, and hence $B^*c=0$. Since $\ker B^*=(\ran B)^\perp$, we have $Qc=c$. 
    
    Moreover, $\sum_{j=1}^bc_j\rho_j(\xi_*)=B^*c=0$. By~\eqref{eq:uj}, the function $\sum_{j=1}^bc_j u_j(s,\xi_*)$ has no pole at $\lambda$ and converges in $H^1(\Omega)$ as $s\to\lambda$ to a function $h_c\in\mathcal{H}_\lambda$ with zero outer trace and inner traces $c_je$. The vanishing of this residue also gives
    \[
        \ell_s\left(\sum_{j=1}^bc_ju_j(s,\xi_*)\right)=F_s^{(0)}(\xi_*)c=F^{\reg,(0)}(s,\xi_*)c.
    \]
    Passing to the limit as $s\to\lambda$ and using $M_\lambda^{(0)}(\xi_*)c=0$ and $B^*c=0$, we obtain
    \[
        \ell_\lambda(h_c)=F^{\reg,(0)}(\lambda,\xi_*)c,\qquad Q\ell_\lambda(h_c)=0,
    \]
    where the superscript $(0)$ again means that column $0$ is omitted. Using Green's formula,~\eqref{eq:flux} and $\int_{\Gamma_j}\nu_1~\dd\sigma=0$, we obtain
    \begin{align*}
    \mathfrak{a}_\lambda(h_c,e)&=-i\sqrt{\lambda}\sum_{j=1}^bc_j\int_{\Gamma_j}\nu_1~\dd\sigma=0,\\
    \mathfrak{a}_\lambda(h_c,h_c)&=\sum_{j=1}^b\overline{c_j}\ell_{j,\lambda}(h_c)=c^*Q\ell_\lambda(h_c)=0.
    \end{align*}
    By~\eqref{eq:cone-zero}, write $h_c=\gamma e+\phi+\psi$ with $\phi\in E^D(\lambda)$ and $\psi\in E^N(\lambda)$. The outer trace and~\eqref{eq:seed-choice} force $\gamma=0$ and $\psi|_{\Gamma_0}=0$. Boundary unique continuation~\cite[Lemma~4.4]{Roh25} then gives $\psi=0$. Thus $h_c\in E^D(\lambda)$, and its inner traces give $c=0$. This proves the claim.

    We now choose all boundary coefficients by
    \[
        c_j(s,\xi)=(-1)^j\det M_s^{(j)}(\xi),\qquad 0\leq j\leq b.
    \]
    These functions are real analytic on $I\times\R^2$, and $c_0(\lambda,\xi_*)\ne0$. 
    The cofactor identity gives $M_s(\xi)c(s,\xi)=0$. Since $\varepsilon P+Q$ is invertible for $s\ne\lambda$, the family
    \[
    h_s(\xi)=\sum_{j=0}^bc_j(s,\xi)u_j(s,\xi)
    \]
    satisfies $\ell_s(h_s(\xi))=0$ for each $\xi$. When $b=0$, this construction simply gives $c_0=1$ and $h_s(\xi)=u_0(s,\xi)$.

    By~\eqref{eq:uj}, the family has the expansion~\eqref{eq:h-residue}, with
    \[
    a(\xi)=\sum_{j=0}^bc_j(\lambda,\xi)\rho_j(\xi).
    \]
    The regular part and the residue are real analytic. Taking residues in $\ell_s(h_s(\xi))=0$ gives $\ell_\lambda(a(\xi))=0$, and $\rho_j(\xi)\in E^D(\lambda)$ gives $a(\xi)\in E^D(\lambda)$.
\end{proof}

\begin{lemma}
    \label{lem:energy-residue}
    Suppose that $u_s\in\mathcal{H}_s$ for real $s\ne\lambda$ near $\lambda$ and that
    \[
    u_s=(s-\lambda)^{-1}(u^D+u^N)+u_0+O(s-\lambda)\qquad\text{in }H^1(\Omega),\qquad u^\#\in E^\#(\lambda).
    \]
    Then
    \begin{equation}
    \label{eq:residue}
    \mathfrak{a}_s(u_s,u_s)=(s-\lambda)^{-1}\bigl(\|u^D\|_{L^2}^2-\|u^N\|_{L^2}^2\bigr)+O(1).
    \end{equation}
\end{lemma}

\begin{proof}
    Put $\varepsilon=s-\lambda$ and $w=u^D+u^N$.
    The weak equation gives $\mathfrak{a}_\lambda(u_0,v)=\ip{w}{v}$ for $v\in H^1_0(\Omega)$, while the Neumann condition gives $\mathfrak{a}_\lambda(u_0,u^N)=0$. Since $\mathfrak{a}_\lambda(w,w)=0$, the coefficient of $\varepsilon^{-1}$ in $\mathfrak{a}_s(u_s,u_s)$ is
    \[
        2\Re\mathfrak{a}_\lambda(u_0,w)-\|w\|_{L^2}^2=2\Re\ip{w}{u^D}-\|w\|_{L^2}^2=\|u^D\|_{L^2}^2-\|u^N\|_{L^2}^2,
    \]
    where $\Re$ denotes the real part. This proves~\eqref{eq:residue}.
\end{proof}

\begin{lemma}
    \label{lem:removable-poles}
    Under the assumptions of Lemma~\ref{lem:meromorphic-family}, let $c_j$ and $h_s$ be the families constructed there. Then $h_s(\xi)$ and
    \[
    g_s(\xi)=e_s\mathcal{S}\beta_{h_s(\xi),s},\qquad e_s=e_{(\sqrt{s},0)},
    \]
    extend real analytically to $I\times\R^2$. At $s=\lambda$, both solutions belong to $\mathcal{H}_\lambda$ and satisfy~\eqref{eq:transform}, while $h_\lambda(\xi)$ has the boundary values~\eqref{eq:family} with coefficients $c_j(\lambda,\xi)$.
\end{lemma}

\begin{proof}
    Put $\varepsilon=s-\lambda$ and $e_s=e_{(\sqrt{s},0)}$. Since $\ell_s(h_s(\xi))=0$, Lemma~\ref{lem:exactness} ensures that $\beta_{h_s(\xi),s}$ has an $H^1$ primitive. We take its mean-zero primitive and set $g_s^0(\xi)=e_s\mathcal{S}\beta_{h_s(\xi),s}$ as in~\eqref{eq:primitive}. Since $\beta_{u,s}$ is linear in $u$ and real analytic in $s$, and $\mathcal{S}$ is bounded, it follows from~\eqref{eq:h-residue} that $g_s^0(\xi)$ has at most a simple pole at $s=\lambda$, with residue $T_0a(\xi)$, where
    \[
    T_0a=e\mathcal{S}\beta_{a,\lambda},\qquad a\in E^D(\lambda)\cap\ker\ell_\lambda.
    \]
    For $g=T_0a$, the zero trace of $a$ and~\eqref{eq:traces} give $\partial_\nu g=i\sqrt{\lambda}\nu_1g$. By Green's formula, $\mathfrak{a}_\lambda(g,g)$ is purely imaginary. Hence $\mathfrak{a}_\lambda(g,g)=0$. Applying Green's formula in both arguments, we obtain
    \[
    \mathfrak{a}_\lambda(g,e)=i\sqrt{\lambda}\int_{\partial\Omega}\nu_1g\overline{e}~\dd\sigma=-i\sqrt{\lambda}\int_{\partial\Omega}\nu_1g\overline{e}~\dd\sigma,
    \]
    so $\mathfrak{a}_\lambda(g,e)=0$. By~\eqref{eq:cone-zero}, we may therefore write
    \[
    T_0a=\gamma(a)e+Ta,\qquad Ta\in E^D(\lambda)\oplus E^N(\lambda),
    \]
    with fixed linear maps $\gamma$ and $T$. Replacing $g_s^0(\xi)$ by
    \[
    g_s(\xi)=g_s^0(\xi)-\varepsilon^{-1}\gamma(a(\xi))e_s
    \]
    preserves~\eqref{eq:transform} and gives residue $Ta(\xi)$.

    Put $\Phi_s(\xi)=(\sqrt{s}-\xi_1)g_s(\xi)+i\xi_2h_s(\xi)$ and write $T=T^D+T^N$ according to the direct sum $E^D(\lambda)\oplus E^N(\lambda)$. By~\eqref{eq:diagonal},
    \[
    \mathfrak{a}_s(\Phi_s(\xi),\Phi_s(\xi))=(|\xi|^2-s)\mathfrak{a}_s(h_s(\xi),h_s(\xi)).
    \]
    The Dirichlet and Neumann components of the residue of $\Phi_s(\xi)$ are $(\sqrt{\lambda}-\xi_1)T^Da(\xi)+i\xi_2a(\xi)$ and $(\sqrt{\lambda}-\xi_1)T^Na(\xi)$, respectively. Comparing the coefficients of $\varepsilon^{-1}$ by Lemma~\ref{lem:energy-residue} gives
    \begin{equation}
    \label{eq:pole-gap}
        \|(\sqrt{\lambda}-\xi_1)T^Da(\xi)+i\xi_2a(\xi)\|_{L^2}^2+(\lambda-|\xi|^2)\|a(\xi)\|_{L^2}^2=(\sqrt{\lambda}-\xi_1)^2\|T^Na(\xi)\|_{L^2}^2.
    \end{equation}
    Since $T^N$ acts on the finite-dimensional space $E^D(\lambda)\cap\ker\ell_\lambda$,~\eqref{eq:pole-gap} forces $a(\xi)=0$ whenever
    \[
        \lambda-|\xi|^2>\|T^N\|^2(\sqrt{\lambda}-\xi_1)^2.
    \]
    This defines a nonempty open set. Indeed, for $\xi_2=0$ and $\xi_1<\sqrt{\lambda}$, the above inequality reduces to
    \[
        \sqrt{\lambda}+\xi_1>\|T^N\|^2(\sqrt{\lambda}-\xi_1),
    \]
    which holds whenever $\xi_1$ is sufficiently close to $\sqrt{\lambda}$. Real analytic continuation now gives $a\equiv0$ on $\R^2$.

    Thus $h_s(\xi)$ extends real-analytically across
    $s=\lambda$. Since the residue of $g_s^0(\xi)$ is
    $T_0a(\xi)$, it also vanishes identically. Hence
    $g_s^0(\xi)$ extends real-analytically across
    $s=\lambda$, and the correction term vanishes
    identically. Passing to $s=\lambda$ in the weak
    equation, the boundary conditions, and
    \eqref{eq:transform} yields the remaining assertions.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
    Suppose first that $\Omega$ is connected. It suffices to prove~\eqref{eq:target}. Fix $\lambda\in\sigma(\Delta^D)$ and suppose that~\eqref{eq:index-assumption} holds. Choose
    \[
    N>\dim E^N(\lambda)+\dim\ker(\Delta_O^D-\lambda)
    \]
    distinct unit vectors $\omega_1,\ldots,\omega_N$. The plane waves $e_{\sqrt{\lambda}\omega_j}$ are linearly independent on $O$, and the kernel of the trace map on their span is contained in $\ker(\Delta_O^D-\lambda)$. Their traces on $\Gamma_0$ therefore span a space of dimension greater than $\dim E^N(\lambda)$. At least one of these plane waves has outer trace outside the trace space of $E^N(\lambda)$. After rotating coordinates, we may assume that $e=e_{(\sqrt{\lambda},0)}$ satisfies~\eqref{eq:seed-choice}.

    We can now apply Lemmas~\ref{lem:meromorphic-family}
    and~\ref{lem:removable-poles} to obtain families $h_\xi=h_\lambda(\xi)$ and $g_\xi=g_\lambda(\xi)$ satisfying~\eqref{eq:transform}, with $h_\xi$ having the boundary values~\eqref{eq:family}. The function $c_0(\lambda,\cdot)$ is real analytic and nonzero at $(\sqrt{\lambda},0)$, so it is not identically zero on $D_{\sqrt{\lambda}}$. By~\eqref{eq:orthogonality} and~\eqref{eq:cone-nonnegative}, every matrix $[\mathfrak{a}_\lambda(\Phi_{\xi_i},\Phi_{\xi_j})]_{i,j=1}^m$ with $\xi_1,\ldots,\xi_m\in D_{\sqrt{\lambda}}$ is positive semidefinite. This contradicts Proposition~\ref{prop:comparison} and proves~\eqref{eq:target}, hence~\eqref{eq:main}, when $\Omega$ is connected.

    Now let $\Omega$ have connected components $\Omega_1,\ldots,\Omega_r$, and fix $\lambda=\lambda_j^D(\Omega)$. For every component with $\overline{\mathcal{N}}_{\Omega_\ell}^D(\lambda)>0$, the connected case gives
    \[
        \mathcal{N}_{\Omega_\ell}^N(\lambda)\geq\overline{\mathcal{N}}_{\Omega_\ell}^D(\lambda)+2.
    \]
    Each remaining component contributes at least its Neumann zero eigenvalue. Since at least one component has a Dirichlet eigenvalue at most $\lambda$, the additivity of the counting functions yields
    \begin{align*}
        \mathcal{N}^N(\lambda)=\sum_{\ell=1}^r\mathcal{N}_{\Omega_\ell}^N(\lambda)\geq\sum_{\ell=1}^r\overline{\mathcal{N}}_{\Omega_\ell}^D(\lambda)+r+1
        =\overline{\mathcal{N}}^D(\lambda)+r+1\geq j+2.
    \end{align*}
    This proves~\eqref{eq:main} for general $\Omega$.
\end{proof}

\begin{remark}\label{rem:rcompineq}
    The preceding argument gives the stronger inequality
    \[
        \lambda_{j+r+1}^N(\Omega)<\lambda_j^D(\Omega),\qquad j\geq1,
    \]
    whenever $\Omega$ has $r$ connected components.
\end{remark}

\begin{remark}
    \label{rem:simply-connected}
    If $\Omega$ is simply connected, the contradiction under assumption~\eqref{eq:index-assumption} can be obtained directly from Lemma~\ref{lem:removable-poles}, without Proposition~\ref{prop:comparison}. Indeed, $c_0\equiv1$, and the Dirichlet solution is
    \[
    h_s(\xi)=e_\xi-(|\xi|^2-s)(\Delta^D-s)^{-1}e_\xi.
    \]
    Let $\Pi$ denote the orthogonal projection onto $E^D(\lambda)$. The residue of $h_s(\xi)$ at $s=\lambda$ is
    \[
    a(\xi)=(|\xi|^2-\lambda)\Pi e_\xi.
    \]
    Lemma~\ref{lem:removable-poles} gives $a\equiv0$, hence $\Pi e_\xi=0$ whenever $|\xi|^2\ne\lambda$ and, by continuity, for all $\xi\in\R^2$. For $\phi\in E^D(\lambda)$, this implies $\ip{\phi}{e_\xi}=0$ for all $\xi$. The Fourier transform of the zero extension of $\phi$ therefore vanishes, so $\phi=0$. This contradicts $\lambda\in\sigma(\Delta^D)$.
\end{remark}

\end{document}